\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=157mm,textheight=240mm,centering,headheight=15pt,headsep=16pt]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools,mathrsfs,xcolor,booktabs,array,fancyhdr}
\definecolor{ink}{RGB}{20,71,95}
\definecolor{grey}{RGB}{83,92,99}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Maximal atypical intersections via marked one-motives and mixed Shimura uniformization},pdfauthor={Xiru An}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}

\newcommand{\A}{\mathbb A}

\newcommand{\Lie}{\operatorname{Lie}}
\newcommand{\Opt}{\operatorname{Opt}}

\newcommand{\rev}{dcc83fba67c7c826dbc4f48b7117fd682163087c}
\newcommand{\our}{https://github.com/dawncx0825/JSP001045-ZilberPink/blob/\rev}
\newcommand{\uprev}{25d68c071b4859f800ddbe07a3d51f37830104d2}
\newcommand{\up}{https://github.com/openai/math/blob/\uprev}
\newcommand{\src}[3]{\href{\our/lean/JSP1045/#1.lean\#L#3}{\textsf{\small\detokenize{#2}}}}
\newcommand{\oai}[3]{\href{\up/lean/OAI/AlgebraicGeometry/ZilberPink/#1.lean\#L#3}{\textsf{\small\detokenize{#2}}}}
\allowdisplaybreaks[1]
\begin{document}
\thispagestyle{plain}
\begin{center}
{\Large\bfseries Maximal atypical intersections via marked\\[4pt]
one-motives and mixed Shimura uniformization\par}
\vspace{10pt}
{\large Xiru An\par}
\vspace{4pt}
{\small 29 December 2026\par}
\end{center}
\begin{abstract}
We present a formal proof of the Zilber--Pink finiteness statement for
maximal atypical components in complex semiabelian varieties and mixed
Shimura varieties.
In a semiabelian variety we compare the variation of a marked one-motive
modulo a torsion coset with the excess dimension of a flag orbit. A
motion with the rank required by the period estimates has Zariski closure
equal to the component under study. This reduces finiteness to bounding
the complexity of equations for auxiliary varieties. In the mixed case we explain the
optimal-lift argument in the degree method of OpenAI and its compatibility
with full Hecke correspondences. We also construct a simultaneous system
of algebraic models for the analytic quotients. Two ingredients are a
boundary estimate obtained by subtracting translated forms and a dimension
bound for pairs of projective coordinate maps. The proof uses the
period and arithmetic results of the cited Lean libraries.
\end{abstract}

\section{The finiteness problem}\label{sec:intro}
We study the form of the Zilber--Pink problem stated in
\href{https://mathdb.com/p/jcdc618e50da/zilber-pink-conjecture}{MathDB 316098}.
Let $X$ be a complex algebraic variety with specified special subvarieties.
Fix an irreducible closed $V\subset X$. We call $W$ \emph{atypical} in
$V$ if there exists a special $T$ such that
\begin{equation}\label{eq:atyp}
  W\in\operatorname{Irr}(V\cap T),\qquad
  \dim W+\dim X>\dim V+\dim T .
\end{equation}
We order these $W$ by inclusion, allowing the witness $T$ to change.
The ambient dimension in \eqref{eq:atyp} stays fixed. For instance,
if $V$ is contained in a proper special of smaller dimension than $X$,
then $V$ itself is the unique maximal member. All dimensions of
algebraic sets are Krull dimensions. We take irreducible sets to be
nonempty.

\begin{theorem}[Maximal atypical finiteness]\label{thm:main}
The set of inclusion-maximal $W$ in \eqref{eq:atyp} is finite in each
of the following settings.
\begin{enumerate}
\item $X=G$ is a complex semiabelian variety. The special subvarieties
are the translates $t+H$ of connected closed algebraic subgroups by
torsion points.
\item There is a compatible system as below and an algebraic immersion
$i\colon X\to S_K(D)$ with Zariski open and closed image. A subset
$T\subseteq X$ is special if and only if $i(T)$ is an irreducible
component of the full Hecke image of an embedded subdatum.
\end{enumerate}
\end{theorem}

Here a semiabelian variety is an extension of an abelian variety by a torus.
The torus splits over $\C$ and the extension class is arbitrary.
In the formal definition the map to the abelian quotient is surjective
on points over each local $\C$-algebra. Indeed a fibre over such a
point is a torsor under a split torus. Its factors correspond to
invertible modules, which are free over a local ring. The resulting
local sections impose no group splitting.
We use the algebraic group and its own Zariski topology on complex points.
In the second setting we use the data of Pink \cite{Pink} as encoded in
\oai{Pink}{Pink.System}{135}. To specify the quantifiers, write
$D=(P,\mathcal X)$ for a datum, $K\subset P(\A_f)$ for a compact open
subgroup, and put
\[
  S_K(D)^{\rm top}=P(\Q)\backslash
       \bigl(\mathcal X\times P(\A_f)/K\bigr).
\]
Denote the quotient point by $[x,a]_K$. A compatible system gives normal
quasi-projective models $S_K(D)$ with this quotient topology and
holomorphic maps $\pi_a(x)=[x,a]_K$. It identifies the analytic
local rings wherever $\pi_a$ is a local homeomorphism. The maps
\begin{equation}\label{eq:maps}
  [x,a]_K\longmapsto [x,ar]_L,\qquad
  [x,a]_K\longmapsto [f(x),f(a)]_L
\end{equation}
are algebraic for $r^{-1}Kr\subset L$ and $f(K)\subset L$, respectively,
with $f$ a morphism of data in the second formula. The definition is
simultaneous in $D$ and $K$. Theorem~\ref{thm:main}(2) quantifies over
every such system.

\begin{theorem}[Existence and analytic comparison]\label{thm:exist}
There exists a compatible system as above. In the constructed system,
at every point $y$ of every level the analytic local ring embeds in the
ring of complex-valued function germs. Its image consists precisely of
the germs admitting a representative $h$ on a neighbourhood $U$ of $y$
such that $h\circ\pi_a$ is holomorphic at every $x$ with $\pi_a(x)\in U$,
for every $a$. Theorem~\ref{thm:main}(2) holds on this same system.
\end{theorem}

In fact \src{PinkAllStalks}{all_stalks}{50} proves this comparison
on every compatible system. The condition on $U$ includes branch points. It is stronger than a
comparison on the free locus. We make no assertion about the uniqueness
of an algebraization chosen separately for one analytic quotient.

\paragraph{Method and dependencies.}
Our earlier paper \cite{An} compares defects in a semiabelian fibre
and in a universal family. Here we keep $G$ fixed. The key comparison
charges the motion of a logarithm transverse to a torsion coset to a
change of orbit dimension. Sections~\ref{sec:leaf} and \ref{sec:finite}
explain why the resulting rigidity suffices for the arithmetic argument.
Section~\ref{sec:degree} uses the degree method of OpenAI \cite{OAI}
on any compatible system. Sections~\ref{sec:pure} and \ref{sec:tower}
construct one such system without assuming its existence.
The proofs below cite substantial results on periods, reduction theory
and analytic geometry from the fixed sources \cite{Library,Code}.
We give the intervening arguments in mathematical notation. Linked
declaration names identify the precise inputs, including the ones
whose proofs we do not reproduce.

\subsection{The cost of enlarging a component}\label{sec:defect}
For an irreducible closed $Z$ let $a(Z)$ be the least dimension of a
special containing it, whenever this minimum exists, and put
$\delta(Z)=a(Z)-\dim Z$. In the semiabelian setting $G$ is available
and we write $c(Z)=a(Z)$. In the mixed setting the special-closure
theorem used in Section~\ref{sec:degree} supplies even a least special.
We say that $W$ is \emph{optimal} in $V$ when
$\delta(W)<\delta(Z)$ for every irreducible closed $W\subsetneq Z\subseteq V$,
following the defect convention of Habegger and Pila \cite{HP}.

\begin{lemma}\label{lem:max}
If the minima exist and the special sets are closed, each maximal
atypical $W$ in $V$ is optimal.
\end{lemma}
\begin{proof}
A witness for $W$ gives
$\delta(W)<\dim X-\dim V$. If a strict enlargement $Z$ had
$\delta(Z)\le\delta(W)$, choose a special $T'$ containing $Z$
of dimension $a(Z)$. An irreducible component $B$ of $V\cap T'$
containing $Z$ satisfies
\[
  \dim V+\dim T'=\dim V+\delta(Z)+\dim Z
      <\dim X+\dim Z\le\dim X+\dim B .
\]
Thus $B$ is a larger atypical member. This contradicts maximality.
\end{proof}

\begin{remark}
For a concrete check take $G=\mathbb G_m^2$ and $V$ given by $x+y=1$.
A positive-dimensional proper torsion coset is cut out by a primitive
monomial equation $x^a y^b=\zeta$. Its restriction $x^a(1-x)^b$ is
nonconstant, as its orders at $0$ and $1$ show. Any nonempty intersection with $V$
has the expected dimension zero. A point of $V$ is atypical precisely when both
coordinates are roots of unity. The equations $|x|=|1-x|=1$ give exactly
the two points $(e^{\pm i\pi/3},e^{\mp i\pi/3})$. Both are maximal.
The curve itself is optimal by definition, yet fails \eqref{eq:atyp}.
\end{remark}

\section{Rigidity from a marked logarithm}\label{sec:leaf}

Let $G$ be a complex semiabelian variety, $V\subseteq G$ irreducible
and closed, and $W$ maximal atypical in $V$. For a nonempty closed
subvariety $Y$ put
\[
 c(Y)=\min\{\dim H\mid Y\subseteq t+H,\quad t\text{ torsion},\quad
 H\leq G\text{ connected and algebraic}\}.
\]
The minimum exists since $G$ itself is admissible. We need only the
dimension of a minimizing coset. Lemma~\ref{lem:max}, here
\src{Semiabelian}{maximal_coset_optimal}{90}, gives
\begin{equation}\label{eq:leaf-strict}
 c(W)-\dim W<c(Z)-\dim Z
 \qquad(W\subsetneq Z\subseteq V,\ Z\text{ irreducible and closed}).
\end{equation}
Suppose an analytic motion has Zariski closure $Z$ containing $W$.
To force $Z=W$ it suffices to bound the defect on the right by the
one on the left. We obtain this bound when the differential rank of
the motion is at least $\dim W$ plus the increase in flag orbit rank.

\subsection{The dimension of a moving germ}

Write $\mathfrak g=\Lie G$. Let $u\colon U\to\mathfrak g$ be
holomorphic on a connected open subset of a finite-dimensional
complex vector space. Put $f=\exp_G\circ u$ and let $Z$ be the Zariski
closure of $f(U)$. Fix $a\in U$ and write $r=\operatorname{rank}d u_a$.
The identity principle shows that the image of every nonempty open
subset has the same Zariski closure and that $Z$ is irreducible.

\begin{lemma}\label{lem:leaf-ax}
Suppose $p=\exp_G w\in Z\cap(t+H)$ for a torsion coset $t+H$.
Let $D\subseteq\mathfrak g$ be a complex linear space containing
$\Lie H$ and all $u(s)-w$. Then
\[
                 r\leq\dim Z,\qquad
                 r+c(Z)\leq\dim Z+\dim D .
\]
\end{lemma}

\begin{proof}
Write $P\colon\mathfrak g\to\mathfrak g/D$ for the projection.
On the smooth locus of $Z$, consider the image of the tangent space
under translation to the identity followed by $P$. This is the image
of an algebraic bundle map. On the open set of its maximal rank $k$
it defines a regular map to a Grassmannian. Near any point there, the
bundle map is the differential of $P\log_G$ for a local logarithm.
Different branches differ by constants.

Shrink about $a$ so that the rank of $du$ stays at least $r$. By
density choose $s_0$ in this neighbourhood mapping to the maximal-rank
open set. Near $s_0$ the map $P\log_G$ is constant along $f$.
The constant rank theorem gives a local image manifold of dimension
$k$ for $P\log_G$ on $Z$. Along the fibre through $f(s_0)$ the
differential images all equal the tangent space $R$ of that manifold
at the common value. In particular the Grassmannian map is constant
on the image of a neighbourhood of $s_0$. By Zariski density it is
constant on the full maximal-rank open set. Also $r+k\leq\dim Z$,
since the exponential is locally invertible and the motion is
tangent to the fibre.

Set $B=P^{-1}R$. On the full maximal-rank smooth open $S$ of $Z$, which is connected and contains $f(s_0)$, all logarithmic tangent spaces lie in $B$.
Integrating local logarithms along paths from $f(s_0)$ gives
$S-p\subseteq\exp_G B$, since $u(s_0)-w\in D$. In this step one
adds the logarithmic increments of successive arcs. A global choice
of logarithm on $S$ is unnecessary.

To pass to a torsion coset, form $A=(S\cup\{p\})-p$ and the successive
sum images $H+nA$, beginning with $H$ at $n=0$. These irreducible
constructible sets increase because $0\in A$. Their closures agree at
two consecutive indices by $n=\dim G$ at the latest. The resulting
closure $K$ is stable under addition by $A$ and $H$, hence under
addition by its own points, by density. Each translate $K+x$ for
$x\in K$ is closed in $K$ of the same dimension and therefore equals
$K$. Thus $K$ is a connected algebraic subgroup and $Z\subseteq t+K$.

Every sum image lies in $\exp_G B$ because $H=\exp_G(\Lie H)$.
Its dimension is at most $\dim B$. Indeed it contains a smooth open
part of its closure. Take an ambient neighbourhood $\Omega$ retracting
holomorphically onto a smooth coordinate patch of that part. On
$B\cap\exp_G^{-1}(\Omega)$ the exponential followed by this retraction
and coordinates covers the patch. If the dimension
of the smooth part exceeded $\dim B$, all values in the image would be
critical, contradicting Sard's theorem. This use of constructibility
precedes passage to the closure. Consequently $c(Z)\leq\dim K\leq\dim B=k+\dim D$.
Together with $r+k\leq\dim Z$ this proves both assertions.
\end{proof}

The projected tangent-space argument appears in
\src{GaussMotion}{gauss_motion}{39}. The finite sum step is
\src{SumHull}{sums_hull}{124}, and the resulting estimate is
\src{AxMotion}{ax_motion_bounds}{23}.

\subsection{The mark and its rational affine coset}

In a Betti frame put $E=H_1(G,\Q)$ and let
$\pi\colon E_{\C}\to\mathfrak g$ be the complexified period map.
For a logarithm $v$ the marked structure $M(v)$ has rational space
$E\oplus\Q$, negative weights those of $E$, and quotient $\Q(0)$.
Its filtration is given by
\[
 \theta_v(h,z)=\pi(h)-zv,\qquad
 F^{-1}M(v)=M(v)_{\C},\qquad F^0M(v)=\ker\theta_v,\qquad F^1M(v)=0.
\]
This is the Betti description of the one-motive with mark
$1\mapsto\exp_G v$. We use the sign convention of
\src{MarkBetti}{splitLat}{38}. If $\exp_G\lambda=n\exp_G v$, the lattice
coordinates are $(h,z)=(\lambda-nv,-n)$, identifying the period
$\lambda-nv$ with its homology class. Thus $\theta_v(h,z)=\lambda$.
The rational coordinates split off the last
coordinate, denoted by $\operatorname{pr}$. The filtration retains
the extension data.

Choose $t+H$ attaining $c(W)$, put $L=\Lie H$, and fix
$p=\exp_G w\in W$. Write $S_H\subset E_{\C}$ for the complexified
subgroup homology. The following observation isolates the reason for
using a torsion coset. There exists $e\in F^0M(w)$ with
$\operatorname{pr}(e)=1$ for which
\begin{equation}\label{eq:leaf-affine}
                  e+(S_H\oplus 0)
\end{equation}
is rational and stable under the splitting torus of $M(w)$.

Indeed choose $b\in E$ with $w-\pi(b)\in L$. One obtains such a
$b$ by subtracting a logarithm in $L$ of $p-t$ and multiplying the
remaining logarithm by the order of $t$ to get a period. Choose
$x\in S_H$ lifting $w-\pi(b)$ under $\pi$, with
$x-\bar x\in W_{-2}E_{\C}$. To see this, first project to the abelian
quotient of $G$. The real subgroup periods span the projected Lie
space over $\R$, so a real lift gives the desired projection. The
remaining error lies in $L$ in the toric direction and is corrected
by a complex combination of periods of the connected torus in $H$.
This is precisely the pair of period properties in
\src{RankComparison}{subgroup_periods}{17}.

Now $e=(b+x,1)$ belongs to $\ker\theta_w$ and
$e-\bar e\in W_{-2}M(w)_{\C}$. For these Hodge types the latter
condition together with $e\in F^0$ puts $e$ in Deligne bidegree
$(0,0)$, since $W_{-2}$ is of type $(-1,-1)$. Thus the splitting
torus fixes $e$ and preserves the subgroup homology. The affine
space \eqref{eq:leaf-affine} has rational origin $(b,1)$, proving
the observation. The lift itself need not be rational.

\subsection{Evaluation on a quotient}

For a filtration $F$ let $\mathfrak p_F$ denote the endomorphisms
preserving all its steps. For an algebraic group $N$ acting on that
space, write
\[
 \rho_N(F)=\dim\bigl(\Lie N/(\Lie N\cap\mathfrak p_F)\bigr),\qquad
 m(X)=\rho_{\operatorname{MT}(X)}(F_X)
\]
for the flag orbit rank and its value for a mixed Hodge structure $X$.
All tangent spaces here are complex. Assume now $W\subseteq Z\subseteq V$.
On one fixed rational space consider structures $X$ and $X_s$ for
$s\in U$, with a \emph{single} surjective rational linear map $A$
inducing morphisms of mixed Hodge structures
\[
                 X\longrightarrow M(w),\qquad
                 X_s\longrightarrow M(u(s)).
\]
Let $N$ contain the Mumford--Tate groups of $X$ and every $X_s$.
Auxiliary summands are allowed in the source of $A$.

\begin{proposition}\label{prop:leaf-quotient}
With $q\colon\mathfrak g\to\mathfrak g/L$ the quotient, put
$R_u=\operatorname{span}_{\C}\{q(u(s)-w)\mid s\in U\}$. Then
\begin{equation}\label{eq:leaf-rank}
                     \dim R_u+m(X)\leq\rho_N(F_X).
\end{equation}
\end{proposition}

\begin{proof}
By strictness lift $e$ to $\tilde e\in F^0X$. Consider the map
\[
                 T\longmapsto q\theta_w A(T\tilde e)
                 \qquad(T\in\Lie N).
\]
It kills $\Lie N\cap\mathfrak p_{F_X}$ by filtration compatibility.
It also kills $\Lie\operatorname{MT}(X)$. In fact the inverse image
under $A$ of \eqref{eq:leaf-affine} is a rational affine space
preserved by the splitting torus of $X$ by functoriality. Its
stabilizer is a rational algebraic subgroup, so it contains
$\operatorname{MT}(X)$. Differentiate at the identity, using
$\theta_w(S_H\oplus 0)\subseteq L$. The resulting map on the tangent
space of the $N$-orbit therefore has kernel of dimension at least $m(X)$.

For each $s$, evaluate at the derivative of the first Hodge
cocharacter of $X_s$, which belongs to $\Lie N$. Under $A$ this
derivative acts by the corresponding derivative $T_s$ on $M(u(s))$.
Its eigenvalues are the first Hodge indices $0,-1$. Hence
$\theta_{u(s)}T_s=-\theta_{u(s)}$ and
$\operatorname{pr}T_s=0$. In particular
\[
 \theta_w(T_s e)=\theta_{u(s)}(T_s e)
                =-\theta_{u(s)}(e)=u(s)-w .
\]
The image contains $R_u$. Rank-nullity proves \eqref{eq:leaf-rank}.
\end{proof}

The displacement calculation and its passage through $A$ are
\src{MarkMotion}{mark_displacement}{71} and
\src{MarkQuotient}{quotient_bound}{46}.

\begin{corollary}[Rigidity of the motion]\label{cor:leaf-rigid}
If $\dim W+\rho_N(F_X)\leq r+m(X)$, then $Z=W$ and
$\rho_N(F_X)=m(X)$.
\end{corollary}
\begin{proof}
Use Lemma~\ref{lem:leaf-ax} with $D=q^{-1}R_u$.
Since $\dim D=c(W)+\dim R_u$, Proposition~\ref{prop:leaf-quotient}
gives
\[
 r+c(Z)+m(X)\leq\dim Z+c(W)+\rho_N(F_X).
\]
The assumed inequality gives $c(Z)-\dim Z\leq c(W)-\dim W$.
Equation~\eqref{eq:leaf-strict} forces $Z=W$. Now $r\leq\dim W$
and $\operatorname{MT}(X)\subseteq N$ give equality of the ranks.
\end{proof}

\paragraph{From the group to a finite-fibre chart.}
The group statement is \src{QuotientLeaf}{quotient_leaf_rigid}{68}.
We record precisely the change needed when a chart can ramify.
Let $j:F\to G$ be a morphism with finite fibres on a closed affine
variety. Suppose $C\subset F$ is irreducible closed with
$\overline{j(C)}=W$ and $h:U\to F$ is holomorphic on a connected open set, with
$j h=\exp_G u$ and $jh(U)\subset V$. A local analytic section of
$h$ along $C$ at a point of $C$ puts a relative analytic neighbourhood
in the image. Thus $C\subseteq B:=\overline{h(U)}^{\,\mathrm{Zar}}$,
and $W\subseteq Z=\overline{j(B)}$. Finite fibres give $\dim C=\dim W$
and $\dim B=\dim Z$. Assume the common quotient and group hypotheses
of Proposition~\ref{prop:leaf-quotient}. If the rank test holds with
$C,h$ in place of $W,u$, shrink to a neighbourhood where the rank of
$h$ is at least its central rank, and choose there a point where the
rank of $u$ is locally maximal. At this new point the constant rank theorem applies to $u$.
On each small connected level manifold of $u$, the image of $h$ is in a finite fibre and so is
constant. Thus $\ker du\subseteq\ker dh$ there, and the rank test
holds for $W,u$ at that point. The group result forces $Z=W$, and
the dimension equalities give $B=C$ by irreducibility. See
\src{FiniteLeaf}{finite_chart_leaf}{60}.

The distinguished point $p$ was allowed to differ from $f(a)$.
This freedom permits measurement of the smaller orbit at a point
where the generic Mumford--Tate group is attained, even if the group
drops at the centre of the motion. The remaining arithmetic task is
to bound the complexity of all candidates passing the chart test
uniformly for the fixed input.

\section{From rigid motions to a finite set of subvarieties}\label{sec:finite}

Fix $G$ and $V$ as in Section~\ref{sec:leaf}. The coefficients defining
both may be transcendental. The integer equations used in the proof will
describe the \emph{spread of a lift} of a maximal atypical $W$. Two issues
then arise. One must recover the lift on the original complex fibre, and
the motion test must hold on the spread, where the parameters of that
fibre can move.

\subsection{A single presentation on an open stratum}

Write $k=\overline{\Q}\subset\C$ and $\Gamma=\operatorname{Aut}(\C/k)$.
Let $B\subseteq V$ be irreducible and closed. We use the following
consequences of the marked period construction, with the same data for
every $W\subseteq B$. We detail the inputs because a bound depending
on the choice of $W$ would give no finiteness here.

\begin{enumerate}
\item There are a Zariski open $U$ meeting $B$, a closed set $F$ in an
affine coordinate space, and a morphism $j:F\to G$ with finite fibres
whose image contains $B\cap U$. A coordinate projection $b$ to $\C^a$
is constant on $F$, with value $t$ algebraically independent over $k$.
There is a closed $k$-defined set $D$ containing $F\cap j^{-1}(V)$,
cut out inside the fixed ambient chart by integer polynomials. We allow
additional affine coordinates in this description.
\item On each $\sigma F$ there is a corresponding finite-fibre chart
$j_\sigma$ into a transported group $G_\sigma$, with transported
input $V_\sigma$. Transport preserves torsion cosets, dimensions and
components. Near $z\in\sigma F\cap D$ we have
\[
    y\in D,\quad b(y)=b(z)
    \quad\Longrightarrow\quad y\in\sigma F,\quad j_\sigma(y)\in V_\sigma .
\]
If $\sigma F$ meets $F$, then $\sigma F\subseteq F$ and the return
acts through a transport of $(G,V)$ to itself, compatible with $j$.
\item A fixed affine period system on the base coordinates covers the
chart by period patches. For every $y\in\sigma F$ in such a patch and
every logarithm of $j_\sigma(y)$, its marked mixed Hodge structure
is a quotient of the system at $y$. The system contains a Tate summand
and satisfies the jet and Mumford--Tate estimates used below.
\end{enumerate}

\paragraph{Inputs to the construction.}
Here we invoke the marked family and period estimates in the cited
formalization. The geometric construction
\src{ActualModel}{actual_model}{30} spreads out $G$, $V$ and $B$ together
and takes two sections of a family with a normal crossings compactification.
The relative group is $H^1$ of the mapping cone of restriction
to the disjoint union of the two labelled sections, shifted by $-1$.
Even if the sections coincide, their labels remain distinct. The
cokernel of the diagonal on constants still contributes one line
of weight zero. Choose a Betti frame on a smaller open. Comparison with the
basis attached to the given logarithm identifies the dual fibre
with the marked structure. A rational change of frame on the dual
is absorbed by composing with its inverse, and projection away
from the extra Tate summand gives the desired surjection
(\src{MarkMoved}{Presents.moved_compat}{54},
\src{MarkAffineChart}{marked_affine_chart}{25}).
The choice of a dominant finite-fibre parameter space
precedes the choice of algebra generators. This order permits one to
include the projection $b$ and the coefficients distinguishing the
original fibre among the coordinates. The passage to $U$ is
\src{DenseSystems}{Model.on_open}{43}, with the properties recorded in
\src{Presentation}{Presentation}{16} and \src{Presentation}{Fibre}{55}.

For clarity, the two arithmetic inputs in this passage have different
functions. Generation reduces by restriction to relative affine curves
with two distinct marked sections, connected distinguished fibre and
injective base evaluation. The comparison with the curve is an injection
on the relevant cohomological system after base change. The curve
construction uses the anti-invariant part of a smoothing with involution.
A typical filtration test for a column $v$ measuring a class from a
global form is
\[
             P(a_\epsilon)\, t_\epsilon(v)\in F^1(a_\epsilon)
             \qquad(0<\epsilon\ll1).
\]
Here $P$ is the comparison matrix, and the specialization $t_\epsilon$
agrees on the base with the marking $a_\epsilon$. This is
\src{PrymDivMetric}{Measured.flag}{25}. The simultaneous scalar comparisons
choose the columns over a localization before the test paths are
chosen. The implication from those comparisons to generation uses
\src{PrymDivScalar}{scalar_plan}{12}, \src{PrymFilConclude}{ScalarPlan.analysis}{271}
and \src{PrymStrongApply}{AnalysisPlan.generated}{61}. Here the lower bound $N$ on the auxiliary degree
is set to $3$, since generation requires $N>2$. The two homogeneous
polynomials have degrees $n$ and $2n$ with $n\ge N$, whereas the
smoothing variable $\epsilon$ still tends to zero
(\src{PrymDivHall}{MarkedPolynomial}{16}, \src{PrymSemiProof}{semi_of_live}{21}). The restriction and weight arguments are combined in
\src{PrymDescent}{arithmetic_from_generated}{66}.

Separately, synchronized transport supplies the grid measurements
(\src{ArithAvailability}{Direct.live}{95}). Together with certification of
arcs, these turn generation into the availability hypothesis of the
arithmetic estimates. For a good affine system of bounded size this
gives the jet estimate. The Mumford--Tate estimate also uses the Tate
summand and the weight condition. In particular, these implications are
applied to a system with the realization data just constructed
(\src{DenseArithmetic}{Measured.equip}{31} and
\src{TrueEstimates}{finish_from_generation}{19}). We use the resulting
estimates as inputs in the descent below.

\subsection{Recovering a lift from its spread}

For the above presentation let $\mathcal P$ consist of the irreducible
closed $S\subseteq F$ such that $\overline{j(S)}$ is maximal atypical
in $V$. Closures of algebraic images are Zariski closures. The family is
an antichain. Indeed, inclusion forces equality of image closures by
maximality, and finite fibres preserve dimension. The same argument
shows that each $S$ is a component of $F\cap j^{-1}(\overline{j(S)})$.
Connected algebraic subgroups of $G$ are determined by rational period
subspaces, and torsion points are represented by rational multiples of
lattice vectors. Thus the torsion cosets are countable. Taking finitely
many components per intersection and then per inverse image shows that
$\mathcal P$ is countable
(\src{CosetCount}{countable_torsionCoset}{63}, \src{Lifted}{countable}{37}).
The return property gives
\[
 S\in\mathcal P,\quad \sigma S\cap F\ne\varnothing
          \quad\Longrightarrow\quad \sigma S\in\mathcal P .
\]

\begin{lemma}\label{lem:recover-lift}
For each $S\in\mathcal P$ the set
$Z=\overline{\bigcup_{\sigma\in\Gamma}\sigma S}$ is irreducible,
defined over $k$, and contained in $D$. Moreover, $S$ is an
irreducible component of $Z\cap F$.
\end{lemma}

\begin{proof}
The set $Z$ is the smallest closed $k$-defined set containing $S$.
Choose $x\in S$ avoiding the countably many closed $k$-defined sets
that fail to contain $S$. This uses countable avoidance over $\C$.
Then $x$ is generic over $k$ in $Z$. Its orbit is dense in $Z$ and
any two such generic points are conjugate, by extension of isomorphisms
of their coordinate fields. Equivalently, $Z$ is the locus of $x$
over the algebraically closed field $k$, hence is irreducible.

Take a component $A$ of $Z\cap F$ containing $S$. If $S\subsetneq A$,
no member of $\mathcal P$ contains $A$, by the antichain property.
Also no closed $k$-defined set missing part of $Z$ contains $A$.
Avoid both countable families on $A$. The point obtained is generic
in $Z$, hence equals $\sigma x$ for some $\sigma\in\Gamma$. It belongs
to $\sigma S\cap F$, so $\sigma S\in\mathcal P$, a contradiction.
This is the argument of \src{SpreadFinite}{comp_of_spread}{13}.
\end{proof}

\paragraph{Rigidity on the spread.}
In a connected regular patch representing $Z$, a residual set of points
$z$ is simultaneously generic over $k$ and has the generic
Mumford--Tate group $H$ of the patch. Write $z=\sigma x$ as above.
The fibres over the dense orbit of $t$ contain the corresponding
conjugates of $S$. Consequently
\[
         \dim Z\ \geq\ a+\dim\sigma S .
\]
Indeed, the locus where fibre dimension is at least $\dim S$ contains
the generic parameter orbit. At $z$ the projection $b|_Z$ has a local
analytic section by generic smoothness in the root chart
(\src{SpreadDimension}{spread_dimension}{29}, \src{GenericSection}{stem_split}{30}).

Here is the precise motion test on this patch. Let $f:U_f\to D$
be holomorphic on a connected open set, with image in the period
sector, and with a local analytic right inverse $g$ along $Z$ at
$x_0=f(c)$ in the patch, where $g(x_0)=c$. Let $N\supseteq H$ be
a rational algebraic group containing the Mumford--Tate groups along
$f$. At the flag $\mathcal F$ at $x_0$ suppose
\[
 \dim Z+\rho_N(\mathcal F)
       \leq \operatorname{rank}d f_c+\rho_H(\mathcal F).
\]
We claim $\overline{f(U_f)}=Z$ and $\rho_N(\mathcal F)\leq\rho_H(\mathcal F)$.

At nearby generic $z$ as above, $b\circ f$ is submersive
at $g(z)$, by composing the two sections. Restriction to the fibre costs
exactly $a$ in differential rank. After shrinking, the rank of $f$ is at least its rank at the original centre. Both flag
orbit ranks in the motion inequality are constant on the patch by
\src{FixedRigidity}{generic_flag_rank}{20}. The displayed inequality
therefore gives the vertical rank inequality for $\sigma S$.

More explicitly, at $g(z)$ the submersion $b\circ f$ cuts out a
smooth local fibre. Write $h$ for the restriction of $f$ to a small
connected coordinate ball in that fibre. By the presentation it maps
to $\sigma F$ and $j_\sigma h$ maps to $V_\sigma$. Since
$\sigma S\subseteq Z$ is in this fibre downstairs, $g$ restricts to
a section along $\sigma S$ after shrinking. Thus
\[
 \dim\sigma S+\rho_N(\mathcal F)
 \le \dim Z-a+\rho_N(\mathcal F)
 \le \operatorname{rank}dh_{g(z)}+\rho_H(\mathcal F).
\]
Choose an analytic logarithm of $j_\sigma h$ on this ball. The possible
rational quotient matrices form a countable set. After shrinking the ball, Baire's theorem gives a single
surjective matrix valid on a nonmeagre subset. For fixed weight steps and holomorphic local frames
the remaining filtration conditions are analytic identities. They
therefore hold on the entire ball
(\src{FixedComparison}{fixed_projection}{46}).
Use the auxiliary fibre at $z$ as $X$ and the logarithm of $j_\sigma(z)$
as $w$. Then $m(X)=\rho_H(\mathcal F)$ by generic attainment and
rank constancy. Apply the finite-fibre argument of Section~\ref{sec:leaf}
to $\sigma S$ and $h$. It gives both the orbit rank comparison and
$\overline{h(U_h)}^{\,\mathrm{Zar}}=\sigma S$, where $U_h$ is the ball.

For each such $z$, the germ on the fibre through $g(z)$ maps into $Z$.
In local submersion coordinates, each equation for $Z$ pulled back by
$f$ vanishes on an open part of that fibre, hence on the whole connected
coordinate slice. The base values so obtained are dense locally, since
$b|_Z$ has a section and the chosen points are dense. Continuity and
analytic continuation give $f(U_f)\subseteq Z$ on the connected motion
domain $U_f$. The right inverse gives the opposite inclusion after
taking closure. This proves the required rigidity
(\src{RelativeMotion}{relative_motion}{23}, \src{ConjugateChart}{conjugate_rigid}{48}).

\subsection{The arithmetic descent}

A root chart selects parameter coordinates $a=(x_{i_j})_j$.
Each coordinate $x_i$ satisfies a primitive irreducible integer equation
$P_i(a,x_i)=0$ of positive degree in its last variable, with
$P_{i_j}(a,T)=T-a_j$. The open set is obtained by inverting the product
of the leading coefficients and the resultants of $P_i$ with
$\partial_T P_i$. A root hull is the ordinary analytic closure of a
connected component over this open set
(\oai{ReturnEstimates/Root}{Root.Represents}{80}).
Let $p(Z)$ be the least integer $p$ such that $Z$ is the analytic
closure of a connected component of such a chart with defining
polynomials of degree at most $p$ and coefficients of absolute value
at most $\exp p$. This cost is charged to the root equations only. It excludes the auxiliary polynomial defining the open set. The root representation theorem applies to our
irreducible $k$-defined $Z$.

\begin{proposition}\label{prop:cost-finite}
For a fixed presentation as above, the costs $p(Z)$ of the rigid
spreads are bounded by a single integer.
\end{proposition}

\begin{proof}
Choose a single tensor expression $e$ by
\src{ArithUniformDetection}{sweep_exists}{77}. The choice is uniform
over marks of the fixed good system with Tate summand. Fix a safe
radius parameter $c_0$, a size bound $m_0$ for that system and the
integer input bound $n$ for $D$. With $J$ the free coordinate index
set, the common budget in \src{DirectFamily}{finite_of_rigidity}{24} is
\[
         c_0+m_0+\operatorname{stock}(e)+|J|+n,
\]
where $\operatorname{stock}(e)$ measures the tensor expression. The
choice of patch, centre and spread may vary with this budget fixed.
On a regular period patch of a least-cost chart, choose an integral tensor $v$ detecting $H$.
This means that its stabilizer cuts out $H$ scheme-theoretically and
each integral $H$-fixed $w$ satisfies $Cv=mw$ for an integral
intertwiner $C$ and $0\ne m\in\Z$. Here $C$ commutes with the tensor
representation of the full general linear group over every commutative
ring, with $\|C\|,|m|$ polynomially
bounded in $1+\|v\|+\|w\|$ for fixed tensor dimension. Choose $v$ with norm at most one plus the infimum for this $H$ and $e$
(\src{DirectInitialGroup}{first}{127}).

We recall the quantitative descent in the nonstandard setting of the
period estimates. At a positive infinite scale $u$, write $h\leq
u^{o(1)}$ if $h\leq u^\epsilon$ for every standard rational $\epsilon>0$.
Suppose $p(Z),\|v\|\leq u^{O(1)}$. All input bounds, including the
period system size, safe radius parameter, tensor expression size,
number of extra coordinates and cost of the equations of $D$, are
standard. The following are the return and rank estimates used in
\src{DirectSecondArea}{enter}{38} and \src{DirectLevelAgreement}{confluence}{28}.

\begin{enumerate}
\item For the tensor period matrix $P_e(y)$ take the horizontal graph
$y\mapsto(y,P_e(y)^{-1}v)$. Sampling and the return estimates give a
point $p=(y_*,s_*)$ on this graph and nested root hulls
$L\subseteq T$ through it. The graph on the selected patch lies in $L$.
Each coordinate of $p$ is internally algebraic of degree and logarithmic
height at most $u^{O(1)}$. The respective bounds on degree and logarithmic
coefficient size for the root equations of $L$ are $u^{o(1)},u^{o(1)}$.
For $T$ they are $O(1),O(\log u)$. For each chart the selected
coordinates of $p$ satisfy no nonzero internal integral polynomial
within its corresponding class of bounds. This last independence is
part of \oai{ReturnEstimates/ExactLocus}{Captures}{45}. The chart for
$T$ records the bounded input equations, giving $\pi(T)\subseteq D$
for $\pi(y,s)=y$. The generic group $N$ on the chosen patch of $L$
contains $H$ and has a detector $w$ of norm $\le u^{o(1)}$.
In particular $w$ is $H$-fixed, so an intertwiner $C$ of polynomial
size gives $Cv=mw$ for some nonzero integer $m$. Thus
$N=\operatorname{Stab}(Cv)$.

\item Write $T_e(y,s)=P_e(y)s$. On the regular patch of $T$ take
the level $C T_e=Cv$. At $p$, the vector $s_*=P_e(y_*)^{-1}v$
lies in the fixed de Rham step $F^0$. The coordinate equations
expressing this membership persist on $T$ by the recording property.
Consequently $C T_e$ belongs to the moving $F^0$ there. On the level
this gives $Cv\in F^0$, and $Cv$ belongs to $W_0$ since it does so at
the centre and the weight filtration is fixed. Thus $Cv$ is a rational
Hodge tensor on the level and the groups there lie in $N$
(\src{DirectTransferMatrix}{hears}{77}).
\end{enumerate}

Put $E=\ker(d(CT_e)_p|_{T_pT})$. The infinitesimal motion estimate
places $dT_e(T_pT)$ in $\mathfrak{gl}\cdot v$. For a vector in $E$
write its image as $A\cdot v$. Equivariance gives
$A\cdot(Cv)=0$, hence $A\in\Lie N$. The jet and orbit estimate
\src{ArithRankTarget}{forte}{46} gives the reverse dimension inequality.
Thus $dT_e(E)=(\Lie N)\cdot v$ (\src{DirectLeafDimension}{range}{72}).
At the central flag $\mathcal F$, the map $A\mapsto A\cdot v$
respects the Hodge splitting since the centre's Mumford--Tate group
lies in $H=\operatorname{Stab}(v)$. Strictness identifies the inverse
image of $F_e^0$ with $\Lie H+\mathfrak p_{\mathcal F}$.
Restricting to $\Lie N$ shows that $dT_e|_E$ modulo $F_e^0$
has rank $\rho_N(\mathcal F)-\rho_H(\mathcal F)$
(\oai{Period/FilteredRank}{rank_release}{92}).
It kills $\ker(d\pi|_E)$ since a vertical tangent varies only the
de Rham coordinate within its fixed filtration step. It therefore
factors through $d\pi(E)$. The projected tangents of the horizontal
graph give at least $\dim Z$ independent kernel directions there,
since $T_e$ is constant on that graph. Rank-nullity yields
\[
    \dim Z+\rho_N(\mathcal F)
         \leq\dim d\pi(E)+\rho_H(\mathcal F)
\]
as in \src{DirectLeafDimension}{gain}{108}.

At the sampled point the regularity estimate used in
\src{DirectLevelAgreement}{confluence}{28} gives locally constant rank
of the differential of $CT_e$ restricted to the smooth patch of $T$.
The holomorphic constant rank theorem thus supplies a retraction to the
level inside that patch.

We apply rigidity twice. First, the resulting local analytic
retraction to the level fixes the horizontal graph and acts identically
on $E$ to first order. Its projection has a section along $Z$ given
by the graph, so rigidity gives $\rho_N\leq\rho_H$. Second, project a
local parametrization of $L$. The graph again supplies a section and
the projected rank is at least $\dim Z$. The rank comparison just
proved makes rigidity applicable, giving
$\overline{\pi(L)}=Z$ by \src{DirectLeaf}{basin_eq}{100}.

The projection estimate for root charts now gives $p(Z)\leq u^{o(1)}$.
Reapplying the short detector estimate to the original chart gives
$\|v\|\leq u^{o(1)}$, by the near-minimal choice
(\src{DirectDescent}{descend}{55}). If $u=\max(p(Z),\|v\|)$ were infinite
this would imply $u\leq u^{1/2}$. Thus each internal cost is limited.
For transfer fix the stage (including the affine system) and the
budget. Quantify over all requests satisfying the motion test and
the input bounds at this stage. If their costs were unbounded,
transfer to a sufficiently saturated model of the estimates would
give such a request exceeding an infinite integer. The stage is
unchanged, so the preceding argument applies to this request, a
contradiction (\src{DirectFinite}{stage_bound}{29}).
\end{proof}

\paragraph{Conclusion for $G$.}
For $p(Z)\leq m$, the integer output lemma realizes $Z$ as a component
of a locus cut out inside the ambient chart by polynomials of degree
and absolute coefficient size at most $3^m$. In a fixed number of
variables there are finitely many such polynomials, finitely many
subsets of that list, and finitely many components for each subset
(\src{FinitePool}{finite_pool}{12}, \src{DirectFinite}{stage_finite}{57}).
There are thus finitely many spreads. Each $Z\cap F$ has finitely
many components, so Lemma~\ref{lem:recover-lift} gives finitely many
$S$ (\src{ComplexFamily}{complex_fibre_finite}{20}). This argument
gives an existence bound, with no assertion of a computable
enumeration for arbitrary complex semiabelian input.

Every maximal atypical $W\subseteq B$ meeting $U$ occurs as
$\overline{j(S)}$ for one of these lifts. Indeed, the images of the
finitely many components of $F\cap j^{-1}(W)$ cover $W\cap U$, so
one is dense in $W$. All remaining $W$ lie in the finitely many
components of $B\setminus U$, each of smaller dimension. Induct on
$\dim B$, starting with $B=V$, always keeping maximality relative to
the original $V$ (\src{DenseInduction}{finite_on_strata}{14}). This
proves the semiabelian assertion.

\section{The mixed case by lifting optimal subvarieties}\label{sec:degree}

Fix a compatible system. We first match two descriptions of the
special subvarieties. We then explain the transfer of degree estimates
from auxiliary affine varieties. In this section we use the mixed
period and degree theory of \cite{OAI,Library}, with the realization
and arithmetic inputs of \cite{Code}. The conclusions about recursive
bounds in this section pertain to the mixed case.

\subsection{Full Hecke correspondences}
Write $f\colon E\hookrightarrow D$ for a subdatum, with group map
also denoted by $f$. For $r\in P(\A_f)$ put
\[
 A(r)=\{\,[f(y),f(b)r]_K\mid y\in\mathcal X_E,\ b\in P_E(\A_f)\,\}.
\]
For $B\subset S_K(D)$ let $\mathcal H_r(B)$ be the set of all
$[x,ar]_K$ with $[x,a]_K\in B$. The choice of representative before
multiplication matters.

\begin{lemma}\label{lem:hecke}
As $f$ and $r$ vary, the irreducible components of
$\mathcal H_r(A(1))$ are exactly the images of connected components
of subdata with adelic translations.
\end{lemma}
\begin{proof}
The rational action in the double quotient commutes with right
multiplication. Changing representatives thus gives
\begin{equation}\label{eq:hecke}
 \mathcal H_r(A(1))=\bigcup_{k\in K} A(kr).
\end{equation}
Only finitely many distinct terms occur in this union since $K\cap rKr^{-1}$
is open in the compact group $K$. For $u=kr$ take the intermediate level $uKu^{-1}$
and a compact open source level contained in its inverse image
under $f$. This expresses $A(u)$ by the maps in \eqref{eq:maps}.
Closedness and irreducibility of the connected images follow from
\src{MixedComponentCover}{spec}{80} applied to
\src{MixedComponentCoverSystem}{System.house}{143}. The special-image and dimension results
\src{HeckeDimension}{special_iff_components}{53} and
\src{HeckeDimension}{dimension_at}{39} give closed irreducible images of
connected components of the common dimension
\[
               d_E=\dim_{\C}\bigoplus_{p<0,\,q}\mathfrak p_{E,\C}^{p,q},
\]
where the sum ranges over all pairs with negative first index in the
adjoint decomposition at a point of $\mathcal X_E$. Indeed the tangent
space of the subdomain has this dimension and the quotient image has
the same dimension. Transitivity conjugates the decompositions, so
$d_E$ is independent of the point. The source has finitely many
components by the finite class number argument below.

In a finite union of irreducible closed sets of the same dimension
none can be properly contained in another. Every irreducible subset
of the union lies in one member, so the distinct images are precisely
the components. Applying this twice, first within each translate
and then to \eqref{eq:hecke}, proves the result since the term $k=1$
retains every branch of $A(r)$. Restriction to an open and closed
union of components keeps or discards each branch in its entirety.
\end{proof}

\subsection{Two inequalities for a correspondence}
We describe the part of the degree argument that controls the
direction of optimality. A \emph{tile} consists here of a closed affine
base $M$ with a specified special geometry on every power $M^r$.
Its amplitude $a_M$ is the dimension of the special closure. In
$M^r\times\C^j$ give an irreducible set $U$ the integer defect
\[
            d_M(U)=a_M(\operatorname{pr}_{M^r} U)-\dim U .
\]
The free coordinates contribute to the second term only. This defect
can be negative. Amplitudes and dimensions are unchanged upon taking
Zariski closure.

For any locally closed $Y$, let
$\Opt(Y)$ consist of the irreducible relatively closed $W\subseteq Y$
such that $\delta(W)<\delta(Z)$ for every irreducible relatively
closed $Z$ with $W\subsetneq Z\subseteq Y$ \cite{HP}. We use the
same convention with the integer defect of a tile.

We use tiles satisfying \oai{Transfer/Tile}{Tile.Spec}{67}.
Their bases and special sets are defined over $\overline{\Q}$.
On each power the special sets form a countable family of closed
irreducible sets with dense special points, and every irreducible
subset has a least special closure. The family argument
uses the following additional condition. For irreducible
$A\subseteq B\subseteq M^r$ and any projection $q$ selecting distinct
factors, one has
\[
 a_M(qB)-a_M(qA)\le a_M(B)-a_M(A).
\]
We use the degree estimates in \href{\up/lean/OAI/AlgebraicGeometry/ZilberPink/AG/Degree.lean\#L33}{\textsf{AG.Degree}}.

Here are the inputs from the period argument in the form needed below.
We spell them out to distinguish two different uniformity assertions.
For the mixed ambient $X$ with its connected-image specials there is a
least special containing any irreducible subset. There is a finite
family of locally closed correspondences $Q_b\subset X\times M_b$,
with projections $p_b,t_b$, such that
\begin{align}
 \delta(p_b U)&\le a_{M_b}(t_b U)-\dim U
       &&\text{for every irreducible } U\subset Q_b, \label{eq:forward}\\
 \overline{p_b U}&=Z,\qquad a_{M_b}(t_b U)-\dim U\le\delta(Z)
       &&\text{for some } b,U \text{ for each closed irreducible } Z .
       \label{eq:back}
\end{align}
Amplitudes of images are taken after Zariski closure.
In \eqref{eq:back} the lift $U$ is irreducible and contained in $Q_b$. The
choice in \eqref{eq:back} may depend on $Z$.
For each tile there is also a computable function $B_b$ with the
following property. If $1\le r\le n$, $j\le n$ and $Y\subset
M_b^r\times\C^j$ is cut out there by integer equations of degrees and
absolute coefficients at most $n$, then every $d_{M_b}$-optimal
subset of $Y$ is an irreducible component of a set cut out there
with both bounds at most $B_b(n)$.

\paragraph{Source of these inputs.}
The first assertion is the correspondence theorem
\src{MixedTransfer}{transfer_theorem}{65} with the hypotheses supplied
in \src{MixedFinal}{combined}{40}. It uses affine period charts closed
under pairing, including a supplementary factor providing the Tate
structure. For the second assertion, the period systems on the powers
are tuned so that the Mumford--Tate orbit rank gives the amplitude of
a point, special points are detected by commutativity, and the required
germ test holds at special points. The implication \src{MixedDegreeBoundInputs}{objective_of_finale}{36}
is applied to the tile estimates in
\src{MixedDegreeEstimates}{periodEstimates}{20}.
In \src{MixedFinal}{combined}{40} the arithmetic service, return,
grid, jet and Mumford--Tate estimates give
\oai{DegreeEstimates/Extraction}{Extracts}{21} for every ready tile
satisfying the geometric specifications. The arithmetic hypothesis
is discharged in \src{Solution}{zilber_pink}{13} using
\src{ArithAvailability}{Direct.live}{95}.
The bounds clause of \oai{Listing/Extraction}{joint_construction}{52}
then gives the integer bound. The degree argument uses this clause
alone, so the target immersion and $V$ need no field of definition
assumption beyond $\C$.

\begin{proposition}[Optimal lifts]\label{prop:lifts}
Fix a locally closed projective immersion $j_X$ of $X$. There are
finitely many affine versions of these correspondences, obtained by
choosing a projective chart, with the following property. For every
irreducible closed $V\subset X$ and every $Z\in\Opt(V)$, some version
has an optimal $W$ in $Q_b\cap p_b^{-1}(V)$ in that chart satisfying
\[
                 \overline{p_b W}=Z,\qquad d_{M_b}(W)=\delta(Z).
\]
In the chart the affine coordinates of $j_X$ serve as the free coordinates.
\end{proposition}
\begin{proof}
Take $U$ in \eqref{eq:back} and a chart meeting $Z$. Restriction over
that chart leaves a nonempty open in $U$ and preserves the two
projection closures and the dimension. Identify this open with its
image in the affine version. It lies over $V$ since $Z\subseteq V$.
Among irreducible supersets of this restriction in the inverse image of $V$ having defect
at most $d_{M_b}(U)$, take $W$ of largest dimension. Replacing it by
its relative closure does not change the defect. A proper irreducible
relatively closed enlargement with no larger defect would contradict
the choice of dimension. Thus $W$ is optimal. Now
\[
 Z\subseteq\overline{p_bW}\subseteq V,\qquad
 \delta(\overline{p_bW})\le d_{M_b}(W)\le d_{M_b}(U)\le\delta(Z).
\]
Optimality downstairs forces equality of the sets and then equality
of every defect. This is the lift used in
\oai{Transfer/Lift}{lifts_of_subset}{30}.
\end{proof}

\subsection{Complex coefficients and degree}
For completeness we give the last counting step. We use the
complex-family theorem \oai{Transfer/ComplexFamily}{complex_bound}{85}
and the affine extension and degree inequalities of
\oai{Transfer/Bound}{Transfer.recursiveBound}{45}. The former passes from
the integer bound on \emph{all powers} of a tile to a computable bound
$f_b(d)$ on the sum of degrees of any finite collection of distinct
optima of a complex algebraic input cut out in the affine space by
equations of degree at most $d$. The free dimension is fixed here.
For fixed output bounds there are only finitely many integer systems
in a fixed number of variables. Summing the B\'ezout bounds over those
systems gives a computable degree sum for integral inputs.
For complex inputs take a universal family with $t$ coefficient
parameters, counted as free coordinates. Its relative powers are
defined inside the tile spaces by integer equations. The family
lemma \oai{Transfer/Family}{bound_family}{112} bounds the degree sum
on any one fibre by a common bound for the total spaces of the first
$t+1$ relative powers. In its proof the projection inequality is used
twice, first for the new factor and then for the preceding factors
(\oai{Transfer/SlackDecrease}{drop}{34}).
The resulting function is computable in $d$ for the fixed tile and
fixed number of free coordinates.

Write $C$ for one affine correspondence and $q$ for projection onto
the free coordinates. In the chosen chart let $S_i(V)$ denote the
normalized representatives of $j_X(V)$ with $i$th coordinate one.
Set
\[
 E=\overline C\cap q^{-1}(\overline{S_i(V)}),\qquad
 O=C\cap q^{-1}(S_i(V)).
\]
Both factors defining $O$ are relatively open in the corresponding
closed factors of $E$. If $\overline C$ is cut out in degree at most
$c_b$ and $\deg_{j_X}V\le d$, then $E$ is cut out in degree at most
$c_b+d$ by \oai{Transfer/Extend}{slice_cut}{92}.
The lift $W$ is relatively closed in $O$, so $W=\overline W\cap O$.
For every irreducible closed $B$ with $\overline W\subsetneq B\subseteq E$,
$B\cap O$ is dense in $B$. Thus $B\cap O$ strictly contains $W$ and
has the same defect as $B$.
Hence $\overline W$ is optimal in $E$. Moreover
\[
 \overline{q(\overline W)}=\overline{S_i(Z)},\qquad
 \deg_{j_X} Z=\deg\overline{S_i(Z)}\le\deg\overline W
\]
by \oai{Transfer/Extend}{degree_le}{77}. For fixed $C$ and $V$,
$\overline W$ determines $W$ and hence $Z=\overline{p_b(W)}$ in $X$.
Assign each member of any finite $\mathcal F\subseteq\Opt(V)$ one lift.
Then
\begin{equation}\label{eq:degree}
       \sum_{Z\in\mathcal F}\deg_{j_X} Z
       \le \sum_b f_b(c_b+d).
\end{equation}
Here $b$ includes the chart. Every summand on the left is at least
one. This gives finiteness of $\Opt(V)$ by taking finite subsets of
arbitrary cardinality if necessary. The immersion exists by
quasi-projectivity. Take $d=\deg_{j_X}V$ and apply
Lemmas~\ref{lem:max} and \ref{lem:hecke}. This proves
Theorem~\ref{thm:main}(2) in every compatible system.

\section{From adelic components to pure coordinates}\label{sec:pure}

We turn to the existence assertion. The construction needs a finite
collection of holomorphic coordinates which is immersive and has the
following compactness property. Over any compact subset of the chosen
target there must be a compact set in the domain meeting every orbit
in the inverse image. The target may be an open part of a projective
variety. This qualification is essential at a cusp.

\subsection{Finitely many sheets}

\begin{proposition}\label{prop:class}
For a rational linear algebraic group $P$ as in the datum and every
compact open $K$, the set $P(\Q)\backslash P(\A_f)/K$ is finite.
\end{proposition}
\begin{proof}
Write $P=N\rtimes L$ by rational Levi decomposition. We use the
reductive compact-representative theorem
\src{AdeleReductive}{reductive_reps}{11} for $L$. It supplies a compact
$C\subset L(\A_f)$ meeting every left $L(\Q)$-orbit. Its proof
uses lattice reduction in a general linear group, a closed orbit
presentation for the reductive subgroup and correction by homogeneous
invariants. The other input is density of $N(\Q)$ in $N(\A_f)$.
In the unipotent coordinates of \src{AdeleUnipChart}{unip_chart}{41}
this follows from finite adelic approximation for the additive group,
since the coordinates and their inverses are rational and respect
the restricted product outside finitely many primes.

Let $K_0$ be a fixed compact open in $P(\A_f)$. Write a given adele
as $uy$, with $u\in N(\A_f)$ and $y\in L(\A_f)$. Choose
$\ell\in L(\Q)$ such that $\ell y\in C$. The open set of $w\in N(\A_f)$
with $\ell wu\ell^{-1}\in K_0$ contains $u^{-1}$. Choose a rational
$w$ in it. Then
\[
           (\ell w)(uy)=(\ell wu\ell^{-1})(\ell y)\in K_0C .
\]
This chooses the approximation after $\ell$ is fixed. The compact
set $K_0C$ is covered by finitely many translates $bK$, giving the
claim (\src{AdeleProduct}{finite_cosets}{49}).
\end{proof}

The domain has finitely many connected components. For fixed $a$ and
a component $\mathcal X^+$ the image of $\mathcal X^+\times\{a\}$
is connected, open and closed. Openness and closedness follow by
saturating the component times $aK$ under $P(\Q)$, a union of pieces
of the same partition. Proposition~\ref{prop:class} therefore reduces
the construction at a given level to finitely many sheets
(\src{PinkSeed}{representatives}{19}, \src{PinkBranches}{partition}{105}).

\subsection{The reduction data at a cusp}
We first treat the pure factors called prime in
\oai{Pink/PureAtoms}{PointedDomain.Prime}{20}. These are nontrivial
$\Q$-simple adjoint factors with absolutely irreducible defining
representation and injective domain marking. On such a domain use
the automorphic line $L$ with peak sections from the pure-domain
construction. We work initially at an integral neat level $K$,
writing $\Gamma_K$ for its arithmetic group on the chosen component.
Here a form on the flag line or one of its successive squares is a
holomorphic equivariant section of moderate growth. In the defining
matrix representation this means
$\|s(gx_0)\|\le C_s(2+\|g\|+\|g^{-1}\|)^{N_s}$.
We use \src{PinkPureSeries}{pure_peak}{173} for the initial line
and \src{PinkPureSeries}{pure_summable}{164} at integral neat levels.
We recall the reduction inputs to make explicit the finiteness and
uniformity used at the boundary.

Take a rational Lie lattice $\Lambda$ and a moving Hodge norm $p$
on the real Lie algebra $\mathfrak p$. For constants $C\ge1$ and
$\tau>0$ set $t_0=C$, $t_{j+1}=C^3t_j^2$. A subspace $E$ of dimension
$j$ is short here if it is spanned by its lattice vectors of norm
at most $t_j\tau$. The reduction theorem
\src{PinkPureBendCone}{prime_positions}{123} gives fixed $C,\tau$ and a
compact set of representatives for the starting positions of the
following motions. After arithmetic translation a point is reached
from one of these positions by an imaginary displacement
$\exp(\mathrm{i}z)$ on the flag. The vector $z$ is a nonnegative
combination of axes for a chain of nonzero short subspaces $E$
at that position. In the notation of the reduction, with $x$ the
transported Hodge element, the identities are
\[
 [E,E]=0,\qquad [E,[E,\mathfrak p]]\subseteq E,\qquad
 e\in E,\qquad [[e,x],v]=v\quad(v\in E)
\]
for the axis $e$ of $E$. The construction retains the short space
at each step of the reduction. Nestedness implies that the
translations commute. The short-space and dilation arguments draw
on \cite{Ser}.

\begin{lemma}\label{lem:planes}
Finitely many cusp parameterizations suffice modulo $\Gamma_K$.
In each one the covering set has coordinates
\[
 \operatorname{Re}z_i=0,\quad \operatorname{Im}z_i\ge0\ (i\in I),
 \qquad |z_j|\le1\ (j\notin I)
\]
for a finite set $I$ of active indices. Real translations of the active
coordinates act by commuting elements $d(a)$. Each unit step
$d(e_i)$ is a nonidentity element of $\Gamma_K$, and at any finer
level a common positive integral multiple of the steps is a period.
Rational vectors $a$ give rational elements $d(a)$. The moving frame
transforms equivariantly, and in this frame forms of the chosen powers
have holomorphic scalar coefficients of polynomial growth on the
enlarged product.
Write $p$ for the parameterization. There is a fixed complex linear
map $R_0$ into the inactive coordinates such that
$w\mapsto p(z+R_0w)$ is a local biholomorphism at zero for every $z$
in the closed core, allowing arbitrary active real parts.
The enlarged product is common to all weights and all sections,
although the growth constants may depend on the section.
\end{lemma}
\begin{proof}
On the compact set of starting positions the norms are uniformly
equivalent. Thus all the required short vectors belong to a bounded
part of $\Lambda$. Their spans and the possible chains form finite
sets (\src{PinkPureStacks}{finite_stacks}{54}).

Fix a chain and one position. In each rational $E$ enclose its
nonzero axis in a small rational box in a lattice basis, avoiding
zero. For nearby positions the axis is a convex combination of the
vertices. Clearing denominators and increasing periods replaces the
vertices by integral directions with nonnegative coefficients. The
coefficients need no longer sum to one. The normalized directions
remain as close to the initial axis as desired
(\src{PinkPureCusp}{finite_directions}{264}).
For a chain of length $s$ use an error smaller than $\rho/(s+1)$ per
space, where $\rho$ is the tolerance of the real lifting lemma.
The simultaneous real lift \src{PinkPureBendLift}{lift}{90} and the
moving-frame construction \src{PinkPureBendCover}{local_planes}{15}
give a parameterization on a slightly larger product of half-planes
and discs with these periods. In particular the lift estimate is
uniform for all nonnegative heights. This is the analytic input
needed to use a single neighbourhood of the starting position.
These are the properties of
\src{PinkPurePlane}{CuspPlane}{13}. The cone of the chosen directions contains all the indicated
displacements, so the covering set above suffices. Take a finite
subcover of the compact set for each chain and unite them
(\src{PinkCuspCover}{LocalPlanes.cover}{13}).
\end{proof}

\subsection{A denominator that detects escape}
Here is the local argument that gives compactness. Pass to a smaller
neat level $J$ excluding the finitely many nontrivial unit steps of
Lemma~\ref{lem:planes}. Write $D$ for a common positive integer period
on one parameterization and rescale the active variables by $D$.
In the equivariant frame, a form of fixed weight at level $J$ has
a scalar expansion holomorphic in
\[
             q_i=\exp(2\pi\mathrm{i} z_i)\ (i\in I),
             \qquad q_j=z_j\ (j\notin I)
\]
on a neighbourhood of the closed unit polydisc. Indeed periodicity
gives the expansion off the coordinate divisors. On a fundamental
strip polynomial growth in $z$ gives at worst powers of logarithms
in the inverse radii. Use the diagonal lines $t\mapsto y+t\mathbf1$.
At each intersection with a coordinate divisor the resulting
logarithmic growth is $o(|t-t_0|^{-1})$, so the singularity
is removable. A small circle about zero avoiding all such intersections
for $y=q^*$ still avoids them for $y$ near $q^*$. The Cauchy integral
on this circle at $t=0$ depends holomorphically on $y$ and agrees with
the original function away from the divisors
(\oai{PurePeriod/DepthRemoval}{remove_depth}{71}). These extensions agree
by density on the common enlarged polydisc
(\src{PinkPureRead}{expansion}{20}). Put $R(q)=\prod_{i\in I}|q_i|$
on the polydisc. A lower bound $R\ge\eta>0$ bounds all heights
on the covering set, hence puts its image in a compact set.

\begin{lemma}[Rational rotations]\label{lem:rotation}
Suppose finitely many such expansions $f_j$ have no common zero
on the closed polydisc away from the active coordinate divisors.
There exist $k\ge0$, $C_1>0$ and finitely many pairs $(j,\zeta)$,
where $\zeta$ rotates active coordinates by roots of unity, such that
\[
            R(q)^k\le C_1\sum_{j,\zeta}|f_j(\zeta q)|.
\]
\end{lemma}
\begin{proof}
At a point $q^*$ let $I_0$ be the active coordinates vanishing there.
Freeze the other variables. Some $f_j$ has a nonzero germ on the
resulting slice, by taking nearby points off the divisors.
In the local ring the ideal generated by its rotations in $I_0$
contains a power of $\prod_{i\in I_0}q_i$. Suppose otherwise. There is a prime
ideal containing all these rotations but missing the product.
Intersect all its rational rotations to obtain a proper invariant
ideal $J$ containing $f_j$. Each prime in the intersection avoids
every $q_i$ with $i\in I_0$. Hence $q_i h\in J$ implies $h\in J$.

If $g\in J$, its restriction $g|_{q_i=0}$, viewed as a germ independent
of $q_i$, also lies in $J$. Indeed put $c=g|_{q_i=0}$. Initially
$c\in J+(q_i)$. Given $c-q_i^n a\in J$ with $n\ge1$, rotate $q_i$
by a root of unity $\zeta$ with $\zeta^n\ne1$, writing $\sigma$
for the substitution. Subtract the rotated relation from $\zeta^n$
times the original one. Since $\sigma a-a$ is divisible by $q_i$,
\[
             (\zeta^n-1)c\in J+(q_i^{n+1}).
\]
Induction and Krull intersection modulo $J$ give $c\in J$
(\src{PinkPureRotation}{constant}{28}).
Subtract the restriction and use saturation to divide by $q_i$.
Repeating with the remaining variables gives
\[
 g=g|_{q_i=0\ (i\in I_0)}+\sum_{i\in I_0}q_i g_i,\qquad g_i\in J .
\]
On the slice the first term is $g(q^*)=0$ since $J$ is proper.
Consequently every member of $J$ vanishes on the slice to every
order, by induction. Analyticity contradicts the choice of $f_j$.
This gives the claimed radical membership, as in
\src{PinkPureRotation}{Invariant.slice}{212} and
\src{PinkPureRotation}{relation}{301}.

Only finitely many rotations enter a germ relation. On a smaller
neighbourhood the coefficients are bounded. Since
$R(q)\le|\prod_{i\in I_0}q_i|$, the desired bound holds locally.
Use a finite subcover and the largest exponent, since $R\le1$.
\end{proof}

Fix a point $x$ of the domain, which may be far from the given patch.
A section $b$ \emph{controls} the patch at $x$ if $b(x)\ne0$ and there
are finitely many sections $a_j$ of the same weight for which bounded
$|a_j/b|$ where $b\ne0$ forces compact representatives on the patch.
Apply Lemma~\ref{lem:planes} anew at the integral neat level $J$
to cover all its orbits. After rescaling the active variables, the map $q$
is injective on each covering strip and
$q(z+R_0w)=q(z)+R_0w$. The expansions extend to a common
neighbourhood of the closed polydisc. Thus the strips give the
finite family of tubes of \src{PinkPureStrip}{PrimePlanes.tubes}{112}.
On the retained subset of each polydisc, and on products of two
such subsets, use the analytic tests for first jets and the
two-by-two evaluation determinants for separation. Peak sections
give pointwise tests. Since these tests extend across the omitted
faces, \src{PinkPureCover}{finite_nonzero}{51} gives a finite
subfamily, even though the retained subsets need not be compact.
Successive squaring of the line makes the weights agree.
The finite-dimensionality theorem \src{PinkGrowthPure}{prime_finite}{53}
and the separation and jet results \src{PinkPureLocal}{TubeCover.tests}{23}
give a weight at level $J$ with a base-point-free finite family and
separation of distinct orbits. Apply Lemma~\ref{lem:rotation} to the
family in the frame. The resulting numerators are rational translates
of forms. We construct a controlling denominator on each region where
one height, say $\operatorname{Im}z_i$, is largest.

Assume $I$ is nonempty. For the largest subspace in the chain take $H=[e,x_{\rm Hdg}]$.
Then $[H,n_j]=n_j$ for every chosen integral direction $n_j$.
The rational algebraic subgroup acting by a common scalar on
these directions contains $\exp(tH)$, with scalar $e^t$.
Rational approximation in its real identity component gives
arbitrarily large positive scalars
(\src{PinkPureEnlarge}{expand_generators}{57}).
Choose a rational dilation $\delta$ conjugating $d(a)$ to $d(ra)$
with $r\ge\max(1,|I|(k+1))$, as supplied by
\src{PinkCuspDecay}{magnify}{13}. Put $\alpha=d(e_i)$.
The points $\delta x$ and $\alpha\delta x$ are distinct modulo
$\Gamma_J$, since $\Gamma_K$ acts freely on this prime domain
(\src{PinkPureSeries}{pure_free}{143}) and $\alpha\notin\Gamma_J$.
Choose a form $s$ nonzero at the first and zero at the second.
In slash notation the denominator is
\[
                    b=(s\mid\delta)-(s\mid(\alpha\delta)).
\]
It is nonzero at $x$. In the coordinates of period $D/r$ the active variables are
$Q_j=\exp(2\pi\mathrm{i}r z_j)$. Since
$\alpha\delta=\delta d(e_i/r)$, the second term replaces
$Q_i$ by $\exp(2\pi\mathrm{i}/D)Q_i$.
The constant term in that variable cancels. All transverse coordinates remain
in a compact polydisc, so the difference in the common frame satisfies
\[
 |b|_{\rm frame}\le C_2\exp(-2\pi r\operatorname{Im}z_i)
       \le C_2 R(q)^{k+1}
\]
by maximality of the height (\src{PinkCuspDecay}{decay}{25}).
All finitely many translates are forms at a common finer level.
If the ratios are bounded by $M$ and there are $h$ numerators, then
\[
          R^k\le C_1 h M C_2 R^{k+1}.
\]
Since $R>0$ on the original domain, this gives compact control.
When $I$ is empty the patch is already compact.

\paragraph{Assembly of the pure model.}
There are finitely many patches and the translations used to refine
levels can be chosen before $x$. At a common normal refinement take
also the finitely many coset translates of the patches. Products of
denominators, after aligning weights, retain the required controls
by multiplying each numerator by the complementary factors
(\src{PinkPurePatch}{LocalControl.global}{37}). Applying the same
finite nonvanishing test to the extended controlling denominators
gives a common weight (\src{PinkPureUniform}{Tube.denominators}{78}).
The tube and boundary
criterion \src{PinkPureSupply}{supply_of_patches}{23} assembles these
pointwise estimates and the jet separation into a finite homogeneous
system. Its map is immersive and has compact representatives over
compact subsets of the open projective target where the boundary
sections do not vanish simultaneously.

Finally the finite collection of prime tests of
\src{PinkPolarTests}{proper_charts}{58} separates tangent directions on a
reductive pointed domain and detects boundedness modulo the adjoint
arithmetic action. Pull back the prime systems and intersect the
finitely many level conditions. The product is immersive by tangent
separation. Compactness in each factor gives the boundedness tests,
and adjoint reduction gives compact representatives at the common
level. This is the pure input to the next section.

\section{Mixed coordinates and the algebraic tower}\label{sec:tower}

The supply of forms obtained from the local planes gives a pure model by
\src{PinkPolarBranch}{pure_model}{27}. We use two of its properties separately.
On a connected reductive domain the coordinates form a holomorphic
immersion, invariant at some level, for which inverse images of compact
sets admit compact sets of representatives. In addition, the individual
coordinates come from form systems with control along the reduction
paths. The second property will allow us to study two maps at once.

Write $M$ for a connected pointed domain, $P$ for its group, $W$ for
the unipotent radical, and $U$ for its weight $-2$ subgroup. Write
$q_M\colon M\to M_0$ for the pure projection. A \emph{branch} on $M$
will mean a holomorphic immersion $b_M$ into a smooth quasi-projective
variety with the invariance and compact-representative properties just
described. We seek branches for which every homomorphism $f\colon M\to N$
of pointed domains satisfies
\begin{equation}\label{eq:paired-tower}
 \dim\overline{\{(b_M(x),b_N(f(x)))\mid x\in M\}}^{\,\mathrm{Zar}}
 \leq \dim_{\C} M .
\end{equation}
Taking $f$ to be the identity controls each individual image. The joint
bound will give algebraicity of the maps between the images.

\subsection{Two polarizations for each central coordinate}

Fix a rational Euler element $E$. For $x\in M$ let $T_x$ be the
$h_x$-invariant lift of $E$ modulo $\mathfrak w_{\C}$ supplied by the
Euler decomposition. Uniqueness follows because the radical has strictly
negative weights. Put
\[
 t_x=T_x-E,\qquad v_x=t_x\bmod\mathfrak u_{\C},\qquad
 C_x=-[E,t_x]-t_x .
\]
Then $v_x$ is real and $C_x\in\mathfrak u_{\C}$. The operator $-\operatorname{ad}(E)-1$
is the identity on $\mathfrak u_{\C}$, so the pair determines $t_x$.
Use all matrix entries $c_\ell=(C_x)_\ell$ in the fixed representation.
This retains even the part of the centre outside the span of commutators.

On $\mathfrak w/\mathfrak u$ let $\beta_\ell$ denote the alternating
form obtained by taking entry $\ell$ of the bracket of two lifts.
There is a rational polarization $B_0$ such that every
$B_\ell=B_0+\beta_\ell$ is a polarization. Indeed, at the base point
a sufficiently large positive integral multiple of a fixed positive
form dominates the finitely many perturbations. Invariance under the
transitive subgroup preserving the forms transports positivity to all
points (\src{PinkPolarFamily}{polar_family}{93}). Thus $B_\ell-B_0$
records exactly the bracket term in the transformation of $c_\ell$.

In rational Darboux coordinates for $B_i$, let $\tau_i$ be the Siegel
period, $w_i=(a_i,b_i)$ the coordinates of $v_x$, and
$z_i=\tau_i a_i+b_i$. Put $Q_i=a_i^{t}z_i$ and $e(s)=\exp(\pi\mathrm{i}s)$.
Our convention is
$B_i((a,b),(a',b'))=a^tb'-b^ta'$ and, for $\alpha=(p,q)$,
\[
  \theta_\alpha(\tau,z)=
  \sum_{n\in\Z^g}e\big((n+p)^t\tau(n+p)+2(n+p)^t(z+q)\big).
\]
Take one finite grid of common denominator $N$ as in
\src{PinkJacobiData}{jacobi_data}{28}.
For each of its characteristics $\alpha$ write
\[
 F_i(\alpha)=e(Q_i)\theta_\alpha(\tau_i,z_i),\qquad
 F_i^0(\alpha)=\theta_\alpha(\tau_i,0).
\]
We use the uniform theta immersion lemma
\src{PinkThetaImmersion}{thetaPoint_imm}{36}. The grid can be fixed so that
the theta vector never vanishes and its projectivization, together with
the period, is immersive for every Siegel period. The proof reduces
the period, uses a finite sample detecting values and tangent vectors
in the reduced region, and transports the samples back by the theta
transformation law.

Adjoin to the pure coordinates all $[F_i]$ and, for each $\ell$, the
single projective point represented by the two blocks
\begin{equation}\label{eq:two-block}
 A_{\alpha\beta}=F_0(\alpha)F_\ell^0(\beta),\qquad
 B_{\alpha\beta}=e(c_\ell) F_\ell(\beta)F_0^0(\alpha).
\end{equation}
Use the open set where both blocks are nonzero. Call the resulting
map $b_M$.

\begin{proposition}\label{prop:theta-branch}
The map $b_M$ is a branch.
\end{proposition}
\begin{proof}
Dividing both blocks by $e(Q_0)$ leaves the phase
$e(c_\ell+Q_\ell-Q_0)$ in the second. The corrected coordinate
$c_\ell+Q_\ell-Q_0$ is holomorphic. Fix $x_0$ and choose a local holomorphic flag lift $g(y)$ from $x_0$
to $y$. Write $\widetilde t=\operatorname{Ad}(g(y))T_{x_0}-E$,
$\Delta=\widetilde v-v_y$, using tildes for the quantities defined
by $\widetilde t$. The flag identities give
$(\tau_i,I_g)\Delta_i=0$ in every Darboux chart and
$(-\operatorname{ad}(T_y)-1)(\widetilde t-t_y)=0$. Hence
\[
 \widetilde Q_i-Q_i=-B_i(v_y,\Delta),\qquad
 \widetilde c_\ell-c_\ell=\beta_\ell(v_y,\Delta).
\]
Thus $z_i$ and $c_\ell+Q_\ell-Q_0$ equal their holomorphic
expressions in the lifted coordinates
(\src{PinkPolarFlag}{hol_z}{268},
\src{PinkPolarFlag}{hol_corrected}{292}).
The pure immersion recovers
the periods locally, and the theta immersion then recovers the $z_i$.
Dividing a nonzero entry of the second block by a nonzero entry of the
first and removing the known theta factors recovers the corrected
coordinate by a local logarithm. These functions detect every tangent
vector. Indeed a vector missed by the pure coordinates is vertical,
the reference $z_0$ detects its middle component, and the corrected
coordinates detect the remaining central component. This is the
differential calculation of \src{PinkPolarImmersion}{immersion_of_reads}{201}.

At neat level the arithmetic group fixes $\mathfrak u$ pointwise
and preserves the chosen forms
(\src{PinkPolarArithmetic}{neat_polar}{58}).
Write $v_{gx}=t_g+A_gv_x$ and $r_i=B_i(t_g,A_gv_x)$.
By \src{PinkPolarCongruence}{theta_level}{88} one may simultaneously
require translations in $2N\Z^{2g}$ in every chart, linear parts
congruent to the identity modulo $2N^2$, and even integral constant
central shifts. The resulting common multipliers are supplied by
\src{PinkPolarTheta}{multipliers}{39}.
The multipliers of $F_i^0$ and $F_i$ are respectively $m_i$ and
$m_i e(-r_i)$, independent of the characteristic.
The change of $c_\ell$ is $r_\ell-r_0$ modulo $2\Z$.
Hence both blocks acquire the same multiplier $m_0m_\ell e(-r_0)$
(\src{PinkPolarTheta}{raw_law}{82}).

Finally take a compact subset of the target. Choose a rational Levi section $\sigma$ of the reductive quotient.
If $H$ is the arithmetic group used for the pure branch and
$\Gamma$ the chosen mixed group, then
$H'=H\cap\sigma^{-1}(\Gamma)$ has finite index in $H$
(\src{PinkJacobiLift}{virtual_lift}{14}).
Write $H=\bigcup_j a_jH'$. If $a_jh'$ moves the base point into
a compact set $S$, then $\sigma(h')$ moves it into $a_j^{-1}S$.
This gives compact representatives for the base after enlarging
$S$ by finitely many translates, as in \src{PinkJacobiLift}{Branch.lift_base}{19}.
Reduce the middle vector by the arithmetic translations in the radical.
In the resulting coordinates put $\rho=\|B\|_\infty/\|A\|_\infty$.
This positive continuous function is independent of the lift. Equation
\eqref{eq:two-block} gives
\[
 \pi\operatorname{Im}c_\ell
 =\log\frac{\|F_\ell\|_\infty\|F_0^0\|_\infty}
                 {\|F_0\|_\infty\|F_\ell^0\|_\infty}-\log\rho .
\]
The first term is bounded on compact base and middle sets, the second
on the prescribed compact target set. Thus only the real central
directions still need reduction. The lattice reduction in
\src{PinkPolarRepresentatives}{vertical_representatives}{14} gives compact
representatives, proving the claim (\src{PinkJacobiBranch}{compact}{16}).
\end{proof}

\subsection{A common reduction and a finite jet argument}

We explain the dimension estimate behind \eqref{eq:paired-tower}.
A finite homogeneous coordinate vector $u$ is used with a positive
weight $w$. Locally there is a nonvanishing holomorphic lift $L$
with $wu=\lambda L$ and both $|\lambda|$ and $|\lambda|^{-1}$ bounded. Along each reduction path $p$,
parametrized by the right half-plane with initial value $p(1)$, we
require a scalar $a$ such that $a(1)=1$, every coordinate of
$a(z)u(p(z))$ is holomorphic inside, continuous up to the boundary
and of polynomial growth, and
\begin{equation}\label{eq:travel-tower}
 |a(\mathrm{i}t)|w(p(1))\leq B w(p(\mathrm{i}t))
 \qquad(t\in\R).
\end{equation}
A single vertical step takes the boundary to the real central slice
without increasing a locally bounded integer height. On this slice
each horizontal step from positive height strictly lowers the height
at every boundary point. At height zero an arithmetic translation
moves the point into a fixed compact set and the starting weighted
vector is a scalar multiple of the translated one with multiplier of
modulus at most one. The horizontal bound $B$ is uniform. The vertical $B$
need only be locally bounded.

\begin{lemma}\label{lem:jet-tower}
On a $d$-dimensional domain, any finite collection of projective
coordinates with these properties for the same reduction has joint
Zariski image dimension at most $d$.
\end{lemma}
\begin{proof}
Take the tensor product of the vectors and the product of their weights.
The path multipliers and bounds multiply. On a nonzero tensor chart,
changing just one index recovers each factor's affine ratios. It
therefore suffices to give the following bound on each of the finitely
many tensor charts.

Choose finitely many holomorphic lifts $L_j$ on coordinate polydiscs
of radius two whose unit polydiscs cover the compact set. Shrinking
charts initially, the scalars comparing the lifts and the weighted
vector are bounded in both directions on the closed larger polydiscs.
For any homogeneous polynomial $H$ of degree $m$ let $S$ be the
maximum of $|H(L_j)|$ on the closed unit polydiscs.
The half-plane maximum principle applied to $H(w(p(1))a(z)u(p(z)))$ propagates
a bound on the weighted vectors at the boundary to the starting point
at a cost $B^m$. Polynomial growth suffices, by dividing by a large
power of $1+\epsilon z$ and letting $\epsilon$ decrease to zero.
Induction on height followed by the vertical step gives
$|H(wu)(x)|\leq C_x^m S$ with locally bounded $C_x$
(\src{PinkJacobiCore}{local_reach}{53}). Compactness of the finitely many
larger chart images consequently gives one $C\geq1$ with
\[
 \max_{j,\ \|v\|_\infty\leq 2}|H(L_j(v))|\leq C^m S .
\]

Select any $d+1$ affine ratios with a common denominator. Homogenize
the $(k+1)^{d+1}$ monomials of separate degrees at most $k$ to degree
$m=k(d+1)$. Choose $N=\lceil m\log_2 C\rceil+2$. Vanishing to order
at least $N$ at every chart centre imposes $O(N^d)$ linear conditions,
so for large $k$ some nontrivial combination $H$ satisfies them.
At a maximizing pair $(j,v)$ apply Schwarz's lemma to
$z\mapsto H(L_j(zv))$ on the radius-two disc. We obtain
$S\leq 2^{-N}C^m S$, hence $S=0$. Propagation gives the polynomial
relation throughout the ratio chart. No projection to $d+1$ such
coordinates is dense. On any irreducible component of dimension
greater than $d$, some $d+1$ coordinates would be algebraically
independent. This proves the lemma
(\src{PinkGrowthFrame}{frame_dim}{96}, \src{PinkJacobiFinite}{patch_dim}{61}).
\end{proof}

\begin{proposition}\label{prop:pair-tower}
The branches of Proposition~\ref{prop:theta-branch} satisfy
\eqref{eq:paired-tower}.
\end{proposition}
\begin{proof}
Take the pure domains to be Hodge orbits for the full reductive
quotients, with injective Hodge marking. Strictness for the weight
filtration gives $f(W_M)\subseteq W_N$ and $f(U_M)\subseteq U_N$.
The target marking identifies the descended map $f_0$ on points
(\src{PinkPolarWeight}{descend_pure}{51}). Intersect the pure
source level with the inverse image of the pure target level under
$f_0$. Refine the mixed levels for the theta multipliers, then intersect
the mixed source level with the inverse image of the target level under
$f$. Thus each arithmetic translation at the source works for all
four families of coordinates, pure and relative, source and target.

Here are the path estimates used in this construction.
The pure reduction height is the least number of doublings needed
to reach the compactness threshold, minimized over derived lifts.
Local continuous changes of lift give local boundedness. The reductive
reduction lemma gives horizontal paths doubling the size at every
boundary point. Lift these paths keeping $T_x$ fixed
(\src{PinkJacobiPath}{choose_descent}{24}). The target invariant lift is then constant as well. Indeed
$T_x=T_y$ is equivalent to $h_x(a,a)=h_y(a,a)$ for all
$a\in\C^\times$, an equality preserved by $f$
(\src{PinkPolarWeight}{same_T_map}{43}). The pure form estimates apply to both pure projections on these
paths by \src{PinkJacobiPrime}{prime_control}{21}. The horizontal paths lift holomorphically on $\Re z>-1$ with
constant $T$ (\src{PinkPolarHalf}{lift_half}{36}).
For $Y(z)=\operatorname{Im}\tau_i(p(z))$ and $\Re z\ge0$,
Harnack's inequality applied to $v^tY(z)v$ gives
$Y(1)\le |z+3|^2Y(z)$
(\src{PinkThetaSiegelRay}{SiegelRay.quad}{15}).
For fixed real $w_i=(a_i,b_i)$ and characteristic $(p_i,q_i)$,
the absolute values of the summands of $F_i$ are
$\exp(-\pi(n+p_i+a_i)^tY(z)(n+p_i+a_i))$.
The resulting Gaussian sum grows at most polynomially.
Taking determinants in the preceding inequality gives
$w(1)\le |z+3|^{g/2}w(z)$ for $w(z)=(\det Y(z))^{1/4}$.
Thus $(4/(z+3))^g$ is normalized at $1$ and gives boundary
cost at most $4^g$, independent of the path.
Use the product for the two-block vector
(\src{PinkJacobiHorizontal}{center_travel}{59}).

The vertical path acts by $\exp((z-1)X)$ for
$X=(C_x-\overline{C_x})/4$. It fixes the pure and middle coordinates
and changes $C_x$ to $C_x+2(z-1)X$, real on the imaginary axis.
Its image under $f$ uses $df(X)$. For either set of central coordinates
the new phase factor has the form $\exp(r(z-1))$ with $r$ real.
Multiplying both blocks by $\exp(-|r|(z-1))$ gives bounded exponentials
on the half-plane at boundary cost $\exp(|r|)$, locally bounded in $x$
(\src{PinkJacobiVertical}{vertical_center}{49}). The source real slice is preserved by the neat arithmetic
action since all shifts and cross-terms are real. At height zero
apply \src{PinkPolarTube}{tube_compact}{38} with bound zero for compact
representatives and \src{PinkPolarFactor}{factor_level}{56} for the
norm-preserving weighted multipliers.
Lemma~\ref{lem:jet-tower} now applies to all four families together,
as in \src{PinkJacobiPair}{pair_display}{15}.
\end{proof}

\subsection{Algebraization and descent through ramification}

Finite class number and the component decomposition give finitely many
sheets at a common reference level for each datum. Refine to align
the sheet stabilizers with the branch levels. Use a disjoint union of
the coordinate targets. Changing representatives by rational elements
$g,h$ at the two ends replaces $f$ on connected domains by
$h\circ f\circ g^{-1}$, so \eqref{eq:paired-tower} still applies
(\src{PinkBranchBound}{reference}{11}).

At any neat level below the reference level, pull back these coordinates.
We use the normalization theorem for immersive images in
\src{PinkImage}{normalize_chart}{17}, based on the OpenAI normalization
theorem. Properness modulo symmetries and the individual dimension
bound give a smooth quasi-projective model of the image with a
finite map to the coordinate target and a surjective local
biholomorphism from the domain, invariant under sheet identifications.
After refinement the sheet stabilizer has finite index in the
arithmetic group of the branch, so finitely many coset translates
of a compact set of representatives suffice. At a neat level the
sheet projection is a local homeomorphism
(\src{PinkCharts}{neat_charts}{55}). Only the effective action
needs to be free. If $p$ denotes the finite map from the smooth
model and $C$ is compact in that image, representatives over $p(C)$
show that the inverse image of $C$ in the neat quotient is a closed
subset of a compact set (\src{PinkSheetCover}{sheet_cover}{11}).
The connected neat quotient therefore maps to the model by
a proper local homeomorphism.
Its degree may exceed one. The finite-cover form of Riemann existence algebraizes this
remaining cover (\src{PinkCoverModel}{component_cover}{26}). We thus get
a smooth model with an algebraic map to the coordinate target having
finite fibres.

For compatible neat levels $J,L$ the map
\[
 [x,a]_J\longmapsto [f(x),f(a)r]_L,\qquad r^{-1}f(J)r\subseteq L,
\]
is holomorphic in these local charts. The product of the algebraic coordinate maps has finite fibres.
Its restriction to the Zariski closure of the graph thus preserves
dimension, and the image of the graph is dense in that of its closure. By \eqref{eq:paired-tower} this
dimension is at most that of the source component. The graph criterion
\oai{AG/HolExtend}{morph_of_hol_dimZ}{79} applies. Indeed the graph is a
closed analytic subset of its irreducible algebraic closure of the
same dimension, hence fills it. Projection is bijective and is an
isomorphism by normality in characteristic zero. This proves
algebraicity (\src{PinkReference}{maps_of_bound}{48}).

For arbitrary $K$ choose a sufficiently small neat $J$ normal in $K$.
The finite image of $K/J$ acts algebraically. Its normal quasi-projective
orbit space has exactly the required quotient topology and fibres.
For two such quotients take a common finer source level mapping to
both neat covers. The image of this algebraic pair is constructible by
Chevalley's theorem. When the levels are compatible it is the graph
of a continuous map, hence closed in the analytic topology and therefore
Zariski closed. Work on each connected component of the normal source.
For any Zariski closed subset of the product of source and target,
intersect it with the graph and project to the source. This is the
preimage under $x\mapsto(x,f(x))$. It is constructible by Chevalley's
theorem and analytically closed by continuity, hence Zariski closed.
The graph map is therefore Zariski continuous. Its image is irreducible
since each connected component of a normal variety is irreducible.
The projection from the reduced graph is bijective and quasi-finite,
and is birational in characteristic zero. Zariski's main theorem
and normality identify it with the source
(\src{PinkBridge}{morph_iff_graph}{59}).

Finally let $\pi$ be the finite orbit map, $x$ a smooth lift and
$F\circ\pi$ holomorphic at $x$. The trace argument in
\src{PinkAnalyticDescent}{analytic_iff}{515} avoids any freeness assumption.
Choose functions $v$ regular on the inverse image of an affine neighbourhood downstairs and giving local coordinates at $x$ with $F\circ\pi=G(v)$ near $x$, and a regular $b$ equal to
one at $x$ and zero elsewhere on the orbit. Set
\[
 V=(b(1-b),b(v-v(x))),\qquad
 \delta=d(V_0),\quad d(t)(1-d(t))=t,\quad d(0)=0 ,
\]
where $d$ is the analytic inverse of $s\mapsto s(1-s)$ near zero. Then
$w=b-\delta$ vanishes near the other orbit points. Near $x$ we have
$v=v(x)+V'/(1-\delta)$, where $V'$ denotes the remaining entries.
Writing $\operatorname{Tr}$ for the sum over the finite action image,
we obtain locally
\[
 F\circ\pi=
 \frac{\operatorname{Tr}\bigl(w\,G(v(x)+V'/(1-\delta))\bigr)}
      {\operatorname{Tr}(w)} .
\]
Both traces descend analytically. Indeed the entries of $V$ vanish on
the whole orbit. Their monic orbit polynomials have invariant regular
coefficients and specialize to powers of the variable. Successive
Weierstrass division reduces analytic expressions in $V$ to finite
sums of monomials with analytic coefficients downstairs. Taking traces
with regular weights then uses only invariant regular functions.
The denominator at $x$ is the stabilizer order. This proves descent
even at ramified points. The converse follows by pullback, and
the germ map is injective since the analytic model is reduced.
Moreover the quotient map is open, as the saturation of an open set
is open. A function germ whose pullback vanishes near one lift
therefore vanishes downstairs.
For a germ satisfying the pullback condition in
Theorem~\ref{thm:exist}, choose a neat lift and a domain point over it.
The projection to that neat level is locally biholomorphic, so the
pullback to the neat level is holomorphic at the chosen lift.
The trace formula now gives an analytic germ downstairs.
Conversely an analytic representative on a neighbourhood pulls back
holomorphically along every domain projection over that neighbourhood.
Thus the tower has the analytic quotient sheaf at every point
(\src{PinkAllStalks}{all_stalks}{50}).

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:exist}]
Apply Proposition~\ref{prop:pair-tower} to the pure systems of
Section~\ref{sec:pure} and the relative theta coordinates. The preceding
descent produces models and algebraic maps for all data and levels.
Compositions agree on complex points by \eqref{eq:maps} and hence
agree as morphisms of reduced complex varieties. The trace calculation
gives the required description of the analytic germs. Applying
Theorem~\ref{thm:main}(2) to these very models gives the last assertion.
\end{proof}

\appendix
\section{Correspondence with the formal statements}\label{app:code}
The source links refer to one fixed revision of \cite{Code}.
The mathematical assertions have the following logical order. Let
$\mathcal S$ range over compatible systems, let $P(\mathcal S)$ denote
maximal atypical finiteness on all their open and closed unions, and
let $A(\mathcal S)$ denote analytic comparison at all points. Suppressing
the explicit carrier family in the existential quantifier, the root
statement has the form
\[
 \bigl(P_{\rm semi}\ \land\ \forall\mathcal S\,P(\mathcal S)\bigr)
 \quad\land\quad
 \exists\mathcal S\,\bigl(P(\mathcal S)\land A(\mathcal S)\bigr).
\]
In the formal statement the carrier family $R$ and system $s$ are
chosen together with $s.S=\operatorname{spaces}(R)$.
The projection of the existence result to nonemptiness alone is often
called \textsf{system\_exists}. It is a corollary of the construction.
The existential assertion ensures that the universal claim is nonvacuous.

\medskip
\noindent\begin{tabular}{@{}p{.51\linewidth}p{.44\linewidth}@{}}
\toprule
Mathematical step & Linked declaration\\
\midrule
Fixed ambient dimension and maximality & \src{Statement}{Conclusion}{13}\\
Two classes of ambient varieties & \src{Statement}{Semi}{19}, \src{Statement}{Mixed}{27}\\
Mixed defect comparison & \src{Atypical}{maximalOptimal}{13}\\
Quotient motion and rank test & \src{QuotientLeaf}{quotient_leaf_bounds}{23}\\
Descent to the complex fibre & \src{SpreadFinite}{comp_of_spread}{13}\\
Arithmetic input and finite pool & \src{ArithAvailability}{Direct.live}{95}, \src{DirectFinite}{stage_finite}{57}\\
Semiabelian conclusion & \src{SemiFinal}{semiabelian_finiteness}{9}\\
Degree bound and optimality & \src{MixedFinal}{combined}{40}, \src{Pink}{mixedMaximalFinite}{36}\\
Full Hecke images & \src{HeckeUnion}{special_iff_double}{67}\\
Both universal assertions & \src{Solution}{zilber_pink_original}{23}\\
Adelic representatives & \src{AdeleProduct}{finite_cosets}{49}\\
Cusp cover and forms & \src{PinkPureBendCover}{local_planes}{15}, \src{PinkCuspCover}{LocalPlanes.supply}{41}\\
Simultaneous dimension bound & \src{PinkJacobiPair}{models_bound}{65}\\
Analytic comparison & \src{PinkAllStalks}{all_stalks}{50}\\
Construction of the algebraic system & \src{PinkCuspFinal}{mixed_uniformization}{11}\\
Complete statement & \href{\our/Submission.lean\#L10}{\small\textsf{mathdb\_316098\_complete}}\\
\bottomrule
\end{tabular}

\clearpage\paragraph{Verification scope.}
The \href{\our/lean/evidence/uniformization/UniformizationAudit.txt}{entry audit}
in Lean 4.34.1 lists the three axioms \texttt{propext}, \texttt{Classical.choice}
and \texttt{Quot.sound} for the combined theorem. The
\href{\our/lean/README.md}{build guide} distinguishes source checksums,
kernel replay against imported dependencies and a fresh build.
The article groups the formal steps into mathematical arguments.
The prose and the identification of mathematical conventions with
formal definitions remain subject to mathematical review.

\paragraph{Attribution.}
The mixed degree theorem and much of the theory of periods, arithmetic
estimates, algebraic geometry and theta functions are due to OpenAI
and the contributors to \cite{Library}. The present account follows
the direct marked argument and the construction of compatible models
in \cite{Code}. The comparison by transfer through a universal family
in \cite{An} is independent of the direct reduction used here.
OpenAI Codex assisted in the formalization and preparation of this manuscript.

\end{document}